\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,top=.98in,bottom=.96in,headheight=23pt,headsep=15pt,footskip=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.93]{helvet}
\usepackage{microtype,graphicx,booktabs,enumitem,xcolor,titlesec,fancyhdr,caption}
\definecolor{ink}{HTML}{143A4C}
\definecolor{wave}{HTML}{066662}
\definecolor{rust}{HTML}{A34128}
\definecolor{dim}{HTML}{4D616B}
\usepackage[colorlinks=true,linkcolor=wave,citecolor=wave,urlcolor=wave,bookmarksnumbered=true]{hyperref}
\setlist{itemsep=2pt,topsep=3pt,leftmargin=2.2em}
\setlist[enumerate]{label=\textup{(\roman*)}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{rust}{\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{5pt}
\newtheoremstyle{tidy}{7pt}{7pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{tidy}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathsf T}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\lead}[1]{\par\noindent{\bfseries\color{ink}#1.}\enspace}
\DeclareCaptionLabelSeparator{gap}{.\enspace}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{wave}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{first}{\fancyhf{}\renewcommand{\headrulewidth}{0pt}\fancyfoot[R]{\small\color{dim}\thepage}}
\newcommand{\front}[2]{%
\thispagestyle{first}
\noindent{\sffamily\footnotesize\bfseries\color{wave}LEARNED RESPONSE LABS}\par
\vspace{6pt}\noindent{\color{ink}\fontsize{23.2}{28}\selectfont\bfseries #1\par}
\vspace{3pt}\noindent{\color{ink}\large #2\par}
\vspace{6pt}\noindent{\large Adam Guetz}\hfill{\small\sffamily\color{dim}\releasedate}\par
\vspace{3pt}\noindent{\color{wave}\rule{\linewidth}{.65pt}}\par\vspace{4pt}}

\pdftrailerid{}
\newcommand{\shorttitle}{How much does one disk carry?}
\newcommand{\releasedate}{31 December 2026}
\newcommand{\one}{\mathbf 1}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\To}{T_{\ord}}
\newcommand{\so}{s_{\ord}}
\newcommand{\bP}{\mathbb P}

\newcommand{\cT}{\mathcal T}
\newcommand{\cD}{\mathcal D}
\newcommand{\ang}[2]{\langle #1\,#2\rangle}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Res}{\operatorname{Res}}

\newcommand{\data}[1]{{\small\ttfamily #1}}
\newcommand{\topic}[1]{\par\medskip\noindent{\sffamily\small\bfseries\color{wave}#1}\par\nobreak\smallskip\noindent\ignorespaces}
\hypersetup{pdftitle={How much does one disk carry?},pdfauthor={Adam Guetz},
 pdfsubject={Signed contributions to the m=4, k=1 amplituhedron form}}
\date{\releasedate}
\begin{document}
\front{How much does one disk carry?}{Signed contributions to the $m=4$, $k=1$ amplituhedron form}
\noindent
Four marked disks contribute to the six-particle form. At one interior point
a single disk carries more than a hundred times the entire form. A different
disk, the one with the marks in cyclic order and positive weights, gives the
answer to within one part in a thousand. Both statements follow from the
last row of Table~\ref{tab:opening}.

\begin{center}
\small\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.19}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}crrrrr@{}}
\toprule
& \multicolumn{3}{c}{Other disks} & \multicolumn{2}{c}{After cancellation}\\
\cmidrule(lr){2-4}\cmidrule(lr){5-6}
$s$ & Left & Middle & Right & Their sum & \textcolor{wave}{\bfseries Ordered}\\[1pt]
\midrule
$1/4$    &$-0.0264$   &$+0.1683$     &$-0.2057$   &$-0.06373$&$\color{wave}100.06373$\\
$1/20$   &$-1.7153$   &$+4.2148$     &$-2.5627$   &$-0.06313$&$\color{wave}100.06313$\\
$1/200$  &$-206.5583$ &$+421.5075$   &$-215.0124$ &$-0.06311$&$\color{wave}100.06311$\\
$1/1000$ &$-5247.7440$&$+10537.6945$ &$-5290.0136$&$-0.06311$&$\color{wave}100.06311$\\
\bottomrule
\end{tabular*}
\captionof{table}{\textbf{Percentages of the same form in each row.}
All four disks are real. Left to right refers to the three roots in the reciprocal
coordinate of Section~\ref{sec:triple}. Each entry is rounded separately.
The targets and how to check them are given in Appendix~\ref{sec:checks}.}
\label{tab:opening}
\end{center}

\noindent
Two questions arise. How little can the ordered disk carry? When
cancellations are large, which groups of terms can vary smoothly across the
interior?

\topic{More than eight ninths at six particles}
With six particles the ordered disk always carries more than $8/9$ of the
canonical form, at every interior point and for every projection of the first
kind. This is exact, since its share takes every value above $8/9$. For any
number $n\ge5$ of particles it carries at least $1/18$, although the generic
sum has $2^{n-3}-n+2$ terms. No constant above $8/9$ works for any $n\ge6$.

\topic{Four differentiable choices out of sixteen}
At six particles, in an open family of positive projections containing an
explicit one, a continuously differentiable subtotal must be zero, the ordered term,
the other three together, or the whole form. The subset may be chosen
afresh at each point. Near a triple collision, every one- or two-term
subtotal of the other three diverges. On a real path the leading terms
have ratio $1:-2:1$. Continuity alone permits more choices.

\medskip\noindent
The geometry behind both questions is a conic. For the ordered disk it can be
made into a circle. For the other disks the conic equation shows where their
contributions have poles.

\smallskip\noindent\textcolor{dim}{\small
The exact range at six particles is Theorem~\ref{thm:exact}, and the bound
$1/18$ is Theorem~\ref{thm:share}. One case of Theorem~\ref{thm:exact} rests
on a computation with integer polynomials. Theorems~\ref{thm:triple}
and~\ref{thm:selection} concern cancellation and differentiability.
Appendix~\ref{sec:trace} fixes the signed normalization.}
\clearpage
\section{Which disk, and which term?}\label{sec:setup}

Let $Z$ have $n\ge5$ real rows of length five, with all ordered maximal
minors positive. The $k=1$, $m=4$ amplituhedron is the projectivization
of their positive cone. Fix a target $Y$ in its interior. In an oriented
basis write
\[
 Y=(1,0,0,0,0),\qquad Z_i=(f_i,z_i),\qquad z_i=(\lambda_i,\mu_i)
 \in\R^2\times\R^2 .
\]
The choice of two linear coordinates $\lambda$ vanishing at $Y$ specifies
the projection. It is of the \emph{first kind} if the $\lambda_i$ turn once
counterclockwise, with each turn strictly between $0$ and $\pi$, including
the last turn back to $\lambda_1$. In particular $e_i=\ang{i}{i+1}>0$,
where $\ang{i}{j}=\det(\lambda_i,\lambda_j)$ and labels are cyclic.

The canonical coefficient in these coordinates is
\begin{equation}\label{eq:vol}
 \Omega=4!\,\vol_4(P),\qquad
 P=\{(x,y)\in\R^2\times\R^2:f_i+\lambda_i\cdot x+\mu_i\cdot y\ge0
                      \text{ for every }i\}.
\end{equation}
This is the dual volume formula \cite{ABL}. The slice is bounded and
its vertices are fixed extreme rays divided by positive pairings with
$Y$. Triangulating this slice gives an analytic coefficient in the
interior. Appendix~\ref{sec:trace} compares it with a fan at vertex one.

\lead{Marked disks}
Write $Q$ for the symmetric matrix
\begin{equation}\label{eq:Q}
 (Qu)_i=\frac{u_{i-1}}{e_{i-1}}+\frac{u_{i+1}}{e_i}
    -\frac{\ang{i-1}{i+1}}{e_{i-1}e_i}u_i,\qquad
 \kappa(u)=f^\T Qu,\quad \ell(u)=\mu^\T Qu .
\end{equation}
Its kernel is the span of the columns of $\lambda$, by the recurrence.
A disk is a matrix $D$ of rows $t_i(1,y_i,y_i^2)$ with distinct marks
$y_i\in\bP^1$ and nonzero weights, considered up to changes of
parameter on the conic and common scale. Use homogeneous quadratics
at infinity. The equations are
\begin{equation}\label{eq:marked}
 \operatorname{col}(\lambda)\subset\operatorname{col}(D)
 \subset\ker(\mu^\T Q).
\end{equation}
These are the four-dimensional scattering equations with Veronese
degree two and second spinors $Q\mu$ \cite{HKZ}. The word
\emph{disk} includes complex solutions
when taking the sum. The ordered disk has real cyclically ordered marks
and positive weights in homogeneous real coordinates.

\lead{Conic coordinates}
Choose a third column $u$ completing $\lambda$ to the same space as $D$.
The rows $(\lambda_i,u_i)$ lie on a conic. Generically one can complete
the square by translating $u$ by columns of $\lambda$. The equations
become
\begin{equation}\label{eq:surface}
 u_i^2=\lambda_i B\lambda_i^\T,\qquad B=B^\T,\qquad
 \ell(u)=0,\qquad (u,B)\sim(a u,a^2 B).
\end{equation}
Conversely a smooth conic parametrizes the rows and recovers the
marks and weights. For generic data no two directions are proportional.
The ordered solution will have $B>0$ and $u_i>0$.

\lead{The sign of a term}
Factor the binary form $B$ into two linear forms with evaluations
$L_i,R_i$ on $\lambda_i$. Put
\[
 {\cal T}=\tr\prod_{i=1}^n
 \begin{pmatrix}u_i&L_i\\ R_i&u_i\end{pmatrix},\qquad
 (a,b,d)=(B_{11},B_{12},B_{22}),\qquad
 DB=a\,\dd b\wedge\dd d-b\,\dd a\wedge\dd d+d\,\dd a\wedge\dd b.
\]
At a simple solution take the residue, in order $\ell_1,\ell_2$, of
\begin{equation}\label{eq:form}
 \omega=-\frac{\cT\,\kappa(u)^4}{2^n(\det B)^2\prod_i u_i}
               \frac{DB}{\ell_1\ell_2}.
\end{equation}
Call it $T$. In the chart $a=1$, this means dividing the coefficient of
$\dd b\wedge\dd d/(\ell_1\ell_2)$ by the signed Jacobian of $\ell$ in $(b,d)$.
The share of the disk is $T/\Omega$.

\begin{proposition}[Signed sum]\label{prop:sum}
For generic data there are $2^{n-3}-n+2$ simple disks. Their terms sum
to $\Omega$. For fixed $z$ the identity holds as a polynomial in $f$.
\end{proposition}

The connected prescription \cite{RSV}, the Eulerian count \cite{HKZ},
the six-point quartic \cite{DG,Weinzierl} and the comparison with
Grassmannian residues \cite{ABCT,NVW} are known. Our $k=1$ uses the three-row
Veronese matrix, labeled $k=3$ in \cite{HKZ}. Appendix~\ref{sec:trace}
compares individual determinants. At collisions the sum continues across
poles of its terms. Contributions of single solutions have been tabulated
near factorization, soft and forward limits, including divergent ones that
cancel in the sum \cite{FHZ}. We know of no earlier bound for the share of one
solution.

\section{The ordered section}\label{sec:ellipse}

\begin{theorem}\label{thm:ordered}
Every interior target with a projection of the first kind has a unique
ordered disk. Its conic and its signed term depend real analytically on
the data. In a frame with $B=I$, $u_i=1$ write
\[
 \lambda_i=(\cos\theta_i,\sin\theta_i),\quad
 \theta_{i+1}-\theta_i=2\delta_i,\quad
 w_i=(\cos2\theta_i,\sin2\theta_i),\quad \theta_{n+1}=\theta_1+2\pi .
\]
Then, with $C=\prod_i\cos\delta_i$, $p=Q\one$ and $M=\mu^\T Qw$,
\begin{equation}\label{eq:circle}
 \det M>0,\qquad
 \To=\frac{8C(p^\T f)^4}{\det M},\qquad
 \so=\frac{\To}{\Omega}
     =\frac{C(p^\T f)^4}{3\,\vol_4(P)\det M}.
\end{equation}
\end{theorem}

He, Kuo and Zhang conjecture that exactly one solution is positive at every
interior point of the momentum amplituhedron, and they checked this for up to
eight particles \cite{HKZ}. Theorem~\ref{thm:ordered} is a statement of this
kind for $k=1$ and projections of the first kind. For other kinematics every
solution can be real, one for each ordering of the free marks \cite{CMZ}.

For the proof, note that the shape of an ellipse and the position of a target
at fixed $\lambda$ each have two degrees of freedom. The key is to compare
their boundaries.

\lead{A disk of ellipses}
For a positive definite binary form $B$ take the positive square roots
$u_i(B)$ in \eqref{eq:surface}. Up to scale the forms make an open disk,
with rank-one forms on its boundary. Define
\begin{equation}\label{eq:ellipsemap}
       [B]\longmapsto [\,Z^\T Q u(B)\,].
\end{equation}
Its image has zero $\lambda$ coordinates. Since $Q\lambda=0$, reaching
$Y$ amounts to $\ell(u)=0$ once $Z^\T Qu$ is known to be nonzero.
The preimages are exactly the ordered solutions. Indeed identify
$(a,b,c)$ with the symmetric matrix of diagonal $a,c$ and off-diagonal
$b$. The positive Veronese rows have rank one and are positive
semidefinite. The weights expressing $Y$ as a positive combination
of the $Z_i$ combine them to a definite matrix with zero $\lambda$
coordinates, since the marks are distinct. Send this matrix to the
identity by congruence. The $\lambda$ coordinates then span the
traceless coordinates $(a-c,2b)$. Their Euclidean norm on each such
row is its trace $a+c>0$. This gives the square roots.
Conversely make $B=I$ by an oriented basis change and divide each
row by $u_i$. The unit directions appear in order. The half angles
give marks $(\cos(\theta_i/2),\sin(\theta_i/2))$ with positive weights.

To check \eqref{eq:ellipsemap}, a positive row rescaling $D_0$ changes
$Q$ to $D_0^{-1}QD_0^{-1}$ and $u$ to $D_0u$. A basis change
$\lambda\mapsto\lambda A$ divides $Q$ by $\det A$ and changes $B$ to
$A^{-1}BA^{-\T}$. The map is unchanged. In a circle frame
\begin{equation}\label{eq:p}
       t_i=\tan\delta_i,\qquad p_i=t_{i-1}+t_i>0,\qquad
       \tau=\sum_i t_i,\qquad \sum_i p_i=2\tau.
\end{equation}
Thus the disk maps to the strict section. At its boundary
$u_i=|\lambda_i\cdot b|$ for $b\ne0$ and $Qu\ge0$ by continuity.
It is nonzero since a linear function nonnegative on a full turn
must vanish. Away from the two sign changes $Q$ kills the local linear
function. The two edges of support lie in a facet, since a determinant
on two disjoint cyclic pairs has constant sign on the other rows.
For overlapping pairs complete three consecutive labels to four.
Zero evaluations follow by limits. The interior map is therefore proper.

\lead{Why the derivative is invertible}
Use the circle frame. The derivative of $u$ before projectivizing,
including scale, spans $\one$ and the two columns of $w$. Every nonzero
vector in
\[
                 Q\,\operatorname{span}(\one,w)
\]
has at most four cyclic changes of sign, ignoring zeros. To see this,
let $\psi(\theta)=a+b\cos2\theta+c\sin2\theta$ and let $F=\psi+\psi''$.
The $i$th entry of $Q\psi$ equals
\begin{align*}
 &\int_{\theta_{i-1}}^{\theta_i}
 F(t)\frac{\sin(t-\theta_{i-1})}{\sin(\theta_i-\theta_{i-1})}\,\dd t
 +\int_{\theta_i}^{\theta_{i+1}}
 F(t)\frac{\sin(\theta_{i+1}-t)}{\sin(\theta_{i+1}-\theta_i)}\,\dd t .
\end{align*}
This follows by parts. Insert all zeros of $F$ into the cyclic list of
angles. Each nonzero entry then takes its sign from one of its two
neighboring intervals, in cyclic order. There are at most four changes.
When a new angle is removed, its entry is distributed to its neighbors
with positive coefficients. Indeed for neighbors $\alpha<\beta<\gamma$
the coefficients are $\sin(\gamma-\beta)/\sin(\gamma-\alpha)$ and
$\sin(\beta-\alpha)/\sin(\gamma-\alpha)$. Their denominators are
positive since the original gaps are less than $\pi$. This operation
cannot increase sign changes. The three columns remain independent
modulo $\ker Q$, since a trigonometric polynomial of degree two with
five distinct zeros vanishes identically.

In contrast, a nonzero vector in $\ker Z^\T$ contains six alternating
nonzero entries in order. Intersect its closed sign orthant, with zero
coordinates kept zero, with this kernel and the unit $\ell^1$ sphere.
A vertex of the resulting polytope has support at most six by the
six linear constraints. Independence of five rows forces exactly six,
and their cofactors alternate. This proves transversality.

The open disk therefore maps by a proper local diffeomorphism to the
strict section. The section is convex in an affine slice of the pointed
cone. The cone is pointed by the same sign argument. The image is open
and closed, hence the map is a covering of a simply connected set.
It is one-to-one. The implicit function theorem gives analytic dependence,
including at targets where other disks collide.

\lead{Orientation}
For \emph{any} unit directions making one turn as above and any positive
$Z=(f,\lambda,\mu)$ the determinant
\[
               \det\big((\one,w)^\T Q(f,\mu)\big)
\]
is nonzero by transversality. Its sign is positive. To reduce to five
rows, choose a direction whose two adjoining gaps sum to less than
$\pi$, possible by averaging since $n\ge5$. Move its row linearly to the combination
of its neighbors with the positive sine coefficients above. This fixes
$\lambda_i$ and keeps all ordered maximal minors positive before the
endpoint, by multilinearity and cyclicity in rank five. At the endpoint
the displayed matrix is exactly the matrix for the list with that row
deleted, by the redistribution formula. Induction applies.

For five rows compare with $(\one,\lambda,w)$, which has positive
determinant by the trigonometric Vandermonde formula. Changing to any
other positive frame with the same $\lambda$ has positive determinant
on the quotient by $\lambda$. For the reference frame the displayed
matrix has one positive and two negative eigenvalues. In fact $Q$ has
kernel exactly $\lambda$ and this signature on the quotient, by deforming
the gaps to equal gaps. There its eigenvalues are
$2(\cos(2\pi j/5)-\cos(2\pi/5))/\sin(2\pi/5)$ for $0\le j<5$.
At our solution $p^\T\mu=0$ and $\kappa=p^\T f>0$, so the determinant
is $\kappa\det M$.

Finally in \eqref{eq:form} take $L_i=e^{\mathrm i\theta_i}$ and
$R_i=e^{-\mathrm i\theta_i}$. The rank-one matrices give
$\cT=\prod_i(1+e^{\mathrm i(\theta_{i+1}-\theta_i)})=-2^n C$.
In the chart $a=1$ the two derivative columns of $u$ at the circle
are $\sin(2\theta)/2$ and $(\one-\cos(2\theta))/4$, giving Jacobian
$\det M/8$. This proves \eqref{eq:circle}. Positive row rescalings
preserve the term, and $\lambda\mapsto\lambda A$ with $\det A>0$
divides both $T$ and $\Omega$ by $\det A$. Thus the share is independent
of the circle normalization. \hfill$\square$

\section{A uniform share from plane sections}\label{sec:bound}

\begin{theorem}\label{thm:share}
For every $n\ge5$, every interior target and every projection of the
first kind, $\so\ge 1/18$.
\end{theorem}

The number of complex disks will play no role in the estimate. The
second harmonic $w$ in the Jacobian also gives a family of comparison
polygons in each plane of the volume integral.

\lead{Support numbers}
Stay in the circle frame of Theorem~\ref{thm:ordered}. For $h\in\R^n$ put
$H(h)=\{x:\lambda_i\cdot x+h_i\ge0\}$. When $Qh\ge0$ the consecutive
line intersections give a convex polygon with side lengths $(Qh)_i$.
Indeed these are the signed lengths obtained by subtracting consecutive
vertices. If nonnegative, the sides turn in order and close. Its area is
$h^\T Qh/2$. For a compact convex $L\ne\varnothing$ contained in $H(g)$,
the mixed area $V$ satisfies
\begin{equation}\label{eq:mixed}
  2V(L,H(h))\le g^\T Qh,\qquad
  |L|\,|H(h)|\le V(L,H(h))^2 .
\end{equation}
The first inequality uses the support of $L$ in direction $-\lambda_i$
bounded by $g_i$, even for redundant inequalities. The second is
Minkowski's inequality \cite{Schneider}. Limits include zero side
lengths and lower-dimensional sets.

\lead{The comparison polygons}
Define $q_i=(Qw)_i/p_i$. Write $m_i$ for the unit vector at angle
$\theta_i+\theta_{i+1}$. Substitution in \eqref{eq:Q} gives
\begin{equation}\label{eq:q}
 -q_i=w_i+2\frac{t_{i-1}m_{i-1}+t_i m_i}{t_{i-1}+t_i}.
\end{equation}
The $p$-weighted means of $q$ and $w$ agree by symmetry of $Q$.
Subtract their common mean $\bar w$ to get $q^0,w^0$. Then
$(Qw^0)_i=p_i q^0_i$. Put
\[
 K=\conv\{q_i^0\},\qquad
 \cD=\{\beta\in\R^2:1+\beta\cdot q_i^0\ge0\ \text{for every }i\}.
\]
The origin is interior to $K$ since the weights are positive and
$M=\mu^\T Qw^0$ is invertible. For $\beta\in\cD$ the polygon
$H_\beta=H(\one+w^0\beta)$ has nonnegative side lengths
$p_i(1+q_i^0\cdot\beta)$. The area of $H_{r\beta}$ is quadratic in $r$,
with constant term $\tau$ from \eqref{eq:p} and zero linear term.
Its value at $r=1$ is nonnegative, so
\begin{equation}\label{eq:area}
          |H_{r\beta}|\ge \tau(1-r^2)\qquad(0\le r\le1).
\end{equation}

\lead{One comparison for each slice}
Write $P(y)=H(f+\mu y)$ and
\[
       \eta(y)=\frac{(Qw^0)^\T(f+\mu y)}{\kappa},
       \qquad \kappa=p^\T f .
\]
The linear part of $\eta$ has determinant $\det M/\kappa^2$.
For nonempty $P(y)$, \eqref{eq:mixed} gives
\[
       0\le2V(P(y),H_\beta)\le\kappa(1+\beta\cdot\eta(y))
       \qquad(\beta\in\cD).
\]
Thus $\eta(y)\in K$ by polarity. Write $r$ for the least number with
$\eta(y)\in rK$ and choose $\beta\in\cD$ with $\beta\cdot\eta(y)=-r$.
Use $r\beta$ in the comparison. For $r<1$ this gives
\[
       |P(y)|\le\frac{\kappa^2(1-r^2)^2}{4\,|H_{r\beta}|}
              \le\frac{\kappa^2}{4\tau}(1-r^2).
\]
The boundary $r=1$ is null. The integral of $1-r^2$ over $K$ is $|K|/2$
since $|rK|=r^2|K|$. The change of variables gives
\begin{equation}\label{eq:target}
   \vol_4(P)\le\frac{\kappa^4 |K|}{8\tau\det M},
   \qquad
   \boxed{\displaystyle \so\ge\frac{8C\tau}{3|K|}}.
\end{equation}
The lift coordinates $f,\mu$ have disappeared. The following estimate
finishes the proof of Theorem~\ref{thm:share}.

\begin{lemma}[Angular estimate]\label{lem:angle}
Whenever $0<\delta_i<\pi/2$ and $\sum_i\delta_i=\pi$, the hull in
\eqref{eq:q} satisfies $|K|\le48\,C\tau$.
\end{lemma}

The proof is in Appendix~\ref{sec:angle}. The estimate is delicate only when
the two largest gaps both approach a half turn.

The constant $1/18$ is far from sharp. For six particles
Section~\ref{sec:exact} replaces it by $8/9$, which is exact, and no constant
above $8/9$ works for any $n\ge6$.

\section{The six-particle pencil}\label{sec:pencil}

From now on $n=6$. The four disks then lie on one line of dependencies, and
their shares can be read off from four polynomials on this line. Write the
external frame and a target as
\begin{equation}\label{eq:Z}
 Z=(\one,U,V,H,R)=
 \left(\begin{array}{rrrrr}
 1&2&0&2&0\\1&1&1&-1&1\\1&-1&1&-1&-1\\
 1&-2&0&2&0\\1&-1&-1&-1&1\\1&1&-1&-1&-1
 \end{array}\right),\qquad Y=(1,u,v,\nu,r).
\end{equation}
All ordered five-minors are $48$. Any positive six-row frame is
equivalent to this one by positive row scaling and change of basis,
because the unique relation has alternating signs. Choose any projection of
the first kind at $Y$. The rows $z_i=(\lambda_i,\mu_i)$ of
Section~\ref{sec:setup} are the vectors $(U_i-u,V_i-v,H_i-\nu,R_i-r)$ up to
a linear map. Scale $\mu$ so that this map has determinant one. Then
$f_i=1$, and the constants below are the same for every projection.

\lead{Four roots}
Use $w$ from now on for the six affine weights
\[
 w=2\one+uU+3vV+\nu H+3rR,\qquad
 c_i(x)=w_i+(-1)^{i-1}x .
\]
Then $Z^\T c(x)=12Y^\T$. The two columns $w$ and
$\epsilon= (1,-1,1,-1,1,-1)^\T$ span $\ker z^\T$. They depend on the target
but not on the projection. The target is strict
exactly when every odd-even sum $w_i+w_j$ is positive, since this
is the condition for some $x$ to have all $c_i(x)>0$.
Set
\[
 b_{ij}=12\ang{i}{j},\qquad g_i=\sum_{j<i} c_j b_{ji},\qquad
 D_i=(\lambda_i,g_i),\qquad
 \begin{array}{ll}
 A=c_1c_3c_5,& B=c_2c_4c_6,\\
 E=12\det D_{246},& O=12\det D_{135}.
 \end{array}
\]
Here $B$ is a cubic, replacing the binary form in \eqref{eq:surface}.
The remaining equation and the reduced term at a simple root are
\begin{equation}\label{eq:S}
 S(x)=BE-AO=\sum_{i=0}^4 s_i x^i,\qquad
 t(x)=\frac{E}{A S_x}=\frac{O}{B S_x}.
\end{equation}
Indeed $Qg=12c$ by \eqref{eq:Q} and closure. Thus $g$ parametrizes
the allowed third columns modulo translations and scale. The six rows
lie on a conic exactly when $S=0$. One way to check the classical
six-point identity \cite{NVW,ABCT} is to expand
\[
 \det\big[(a_i^2,a_i d_i,d_i^2,a_i g_i,d_i g_i,g_i^2)\big]_{i=1}^6
       =-12^{-4} S\prod_i b_{i-1,i},\qquad (a_i,d_i)=\lambda_i .
\]
Here $\det D_{i-1,i,i+1}=c_i b_{i-1,i}b_{i,i+1}/12$.
Generically the four disks give distinct dependencies $[c]$, since
$\ker Q=\operatorname{col}(\lambda)$ and five points in general position
determine the conic. They exhaust the quartic.

\lead{The common factor, term by term}
Write $F=\sum_{S(x)=0} t(x)$, initially with simple finite roots.
Then
\begin{equation}\label{eq:fan6}
 F=\sum_{i\ {\rm even}}\frac{1}{A(w_i) B_x(w_i)},\qquad
 T(x)=-\frac{12^5}{48}\,t(x),\qquad \Omega=-\frac{12^5}{48}\,F .
\end{equation}
To see the individual factors, allow arbitrary lift $f$ with $z$ fixed.
Apply the residue theorem on the line to
\[
                      \frac{O(c(x)^\T f)^4}{B S}\,\dd x .
\]
There is no pole at infinity. The residue at a root of $S$ is
$t(x)(c(x)^\T f)^4$. At a root $w_i$ of $B$ it is
$-(c(w_i)^\T f)^4/(A(w_i)B_x(w_i))$. The three simplices in the
fan omit the even labels. On omitting $i$, the cofactor vector of
the projected rows is $(48/12)c(w_i)$ on the remaining labels.
It is a dependency and its sum is $48$. Also
$A(w_i)B_x(w_i)=-\prod_{j\ne i}c_j(w_i)$.
The sum of the four root residues times $-12/48$ therefore equals
the fan polynomial.

By Proposition~\ref{prop:sum} each actual term is a scalar times the
same fourth power for its root, since $Qu$ is proportional to $c(x)$.
Four fourth powers of distinct linear forms up to scale on a pencil
are independent by Vandermonde. Thus the scalars agree individually.
This comparison holds first for generic projected rows. Both sides are
rational functions that agree on a dense set, so it holds at all regular
data. Setting $f=\one$ gives \eqref{eq:fan6}.

For repeated even knots, $F$ is minus the second divided difference
of $1/A$ at those knots, with derivatives for repetitions. This is
strictly negative since $1/A$ has positive second derivative on
the interval in question.

\section{Exactly eight ninths at six particles}\label{sec:exact}

\begin{theorem}\label{thm:exact}
For $n=6$, every interior target and every projection of the first kind,
$\so>8/9$. For every positive frame, the values of $\so$ fill the whole
interval $(8/9,\infty)$.
\end{theorem}

\lead{The share on the pencil}
Let $x_0$ be the root of the ordered disk. All six numbers $c_i(x_0)$ are
positive. Indeed they are proportional to the entries of $Qu$. These are
positive in the circle frame by \eqref{eq:p} and stay positive under
positive row scaling, and the $c_i$ have sum $12$. Put
\[
 W=A_xB-AB_x=\sum_{i=1}^6\prod_{j\ne i}c_j,\qquad
 \chi=\frac{O_x}{O}-\frac{E_x}{E}.
\]
Differentiate $S=BE-AO$ and use $BE=AO$ at $x_0$. This gives
$S_x=-(E/A)(W+\chi AB)$ there, so $t(x_0)=-1/(W+\chi AB)$ by \eqref{eq:S} and
\begin{equation}\label{eq:inverse}
 \frac1{\so}=\frac{F}{t(x_0)}=-F\,(W+\chi AB)\qquad\text{at }x_0 .
\end{equation}
The polynomials $A,B$ and the number $F$ depend only on the target. The
projection enters through $x_0$ and $\chi$. We first bound the part
without $\chi$.

\begin{lemma}\label{lem:knots}
Wherever all six $c_i(x)$ are positive, $-8F\,W(x)\le9$. Equality holds
only if the six numbers are equal.
\end{lemma}
\begin{proof}
On the interval where the $c_i$ are positive, $W$ is positive and
\[
 W_x=A_{xx}B-AB_{xx},\qquad A_{xx}=2(c_1+c_3+c_5),\quad
 B_{xx}=2(c_2+c_4+c_6).
\]
At the left end $A=0<B$. There $W_x>0$, or $W=0$ if all three odd numbers
vanish together. The right end is similar. So $W$ is largest at an interior
point, where $A_{xx}B=AB_{xx}$. A translation of $x$ does not change $F$,
so let this point be $x=0$. Write
\[
 A=x^3+a_1x^2+a_2x+a_3,\qquad B=-x^3+b_1x^2-b_2x+b_3
\]
with the elementary symmetric functions of the odd numbers $c_i(0)$ and of
the even ones. Then $a_1b_3=a_3b_1$ and $W(0)=a_2b_3+a_3b_2$. Hence
\[
 b_3A-a_3B=(a_3+b_3)\,x\,(x^2+q),\qquad q=\frac{W(0)}{a_3+b_3}>0 .
\]
This gives $A$ at the roots of $B$. If the roots are distinct, $F$ in
\eqref{eq:fan6} is the sum of the residues there of the form
\[
 \frac{b_3}{(a_3+b_3)\,x\,(x^2+q)\,B(x)}\,\dd x .
\]
All residues add to zero. The other poles are $0$ and
$\pm\mathrm i\sqrt q$, where
$B(\mathrm i\sqrt q)=(b_3-qb_1)+\mathrm i\sqrt q\,(q-b_2)$. The result is
\begin{equation}\label{eq:knots}
 -F\,W(0)=1+\frac{b_3(qb_1-b_3)}{(qb_1-b_3)^2+q(q-b_2)^2}.
\end{equation}
It extends to repeated roots by continuity. Now insert $b_1=a_1b_3/a_3$
into one of the two terms of $qb_1$ to get
\[
 \frac{qb_1}{b_3}=\frac{b_3}{a_3+b_3}\cdot\frac{a_1a_2}{a_3}
                 +\frac{a_3}{a_3+b_3}\cdot\frac{b_1b_2}{b_3}.
\]
This is a weighted mean of two products of the form
$(r_1+r_2+r_3)(1/r_1+1/r_2+1/r_3)$ with positive $r_j$, so it is at least
$9$. The fraction in \eqref{eq:knots} is then at most
$1/(qb_1/b_3-1)\le1/8$. Equality forces equal odd numbers and equal even
numbers at $x=0$, and these agree by $a_1b_3=a_3b_1$. In that case $W$
is largest only at $x=0$.
\end{proof}

\lead{Stars}
The rest depends on the directions. Pass to the circle frame of
Theorem~\ref{thm:ordered}. Up to a common factor the pencil becomes
\[
 p_i\,\big(1+(-1)^{i-1}(x-x_0)\rho_i\big),\qquad
 \rho_i=\frac1{c_i(x_0)}>0 .
\]
Each of these vectors is a dependency of the rows $\lambda_i$. So there is
a column $h$ with
\begin{equation}\label{eq:h}
 (Qh)_i=(-1)^{i-1}p_i\rho_i ,
\end{equation}
unique up to adding columns of $\lambda$. The third column of the matrices
$D_i$ is $\one+(x-x_0)h$, up to scale and columns of $\lambda$. Expand the
two determinants in this column to get
\begin{equation}\label{eq:chi}
 \chi=h_{\mathrm o}-h_{\mathrm e},\qquad
 h_{\mathrm o}=\frac{\ang35\,h_1+\ang51\,h_3+\ang13\,h_5}
                    {\ang35+\ang51+\ang13},
\end{equation}
with the same average $h_{\mathrm e}$ over the labels $2,4,6$. The weights
in $h_{\mathrm o}$ are the barycentric coordinates of the origin in the
triangle $\lambda_1\lambda_3\lambda_5$. Adding a column of $\lambda$ to $h$
changes neither average.

Call the configuration a \emph{star} if both triangles
$\lambda_1\lambda_3\lambda_5$ and $\lambda_2\lambda_4\lambda_6$ contain the
origin in their interior. Equivalently $\ang{i-1}{i+1}>0$ for every $i$.

\begin{center}
\includegraphics[width=.98\linewidth]{stars.pdf}
\captionof{figure}{\textbf{Six directions on the circle.}
Left, three pairs almost merge. If all $\rho_i$ are equal, the share tends
to $8/9$ as they do. Middle, for the regular hexagon the share is at least
one, and it is unbounded as the $\rho_i$ vary. Right, one gap is large
and the triangle $2\,4\,6$ misses the origin.}
\label{fig:stars}
\end{center}

\begin{lemma}\label{lem:star}
For a star, $\chi<0$.
\end{lemma}
\begin{proof}
All weights in the two averages are positive. By \eqref{eq:Q} the equations
for $h$ and for $p=Q\one$ read
\[
 \frac{h_{i-1}}{e_{i-1}}+\frac{h_{i+1}}{e_i}-\gamma_ih_i
   =(-1)^{i-1}p_i\rho_i,\qquad
 \frac1{e_{i-1}}+\frac1{e_i}-\gamma_i=p_i,\qquad
 \gamma_i=\frac{\ang{i-1}{i+1}}{e_{i-1}e_i}>0 .
\]
Suppose $h_{\mathrm o}\ge h_{\mathrm e}$. Add columns of $\lambda$ to $h$
until $h_2=h_4=h_6=h_{\mathrm e}$. For odd $i$ the equations become
\[
 \gamma_i(h_i-h_{\mathrm e})=p_i(h_{\mathrm e}-\rho_i).
\]
If $h_{\mathrm e}\le0$, all three odd entries lie below $h_{\mathrm e}$,
and so does their average $h_{\mathrm o}$. Hence $h_{\mathrm e}>0$. Now
make the odd entries equal to $h_{\mathrm o}$ instead. For even $i$
\[
 \gamma_i(h_i-h_{\mathrm o})=p_i(h_{\mathrm o}+\rho_i).
\]
If $h_{\mathrm o}\ge0$, all three even entries lie above $h_{\mathrm o}$,
and so does $h_{\mathrm e}$. Hence $h_{\mathrm o}<0<h_{\mathrm e}$, a
contradiction.
\end{proof}

For a star, $F<0<AB$ and $\chi<0$ in \eqref{eq:inverse} give
$1/\so<-F\,W(x_0)\le9/8$.

\lead{All other directions}
Here $\chi$ can be positive, and the two parts of \eqref{eq:inverse} have
to be estimated together.

\begin{proposition}\label{prop:shapes}
If the configuration is not a star, then $1/\so\le9/8-1/400000$.
\end{proposition}

Appendix~\ref{sec:shapes} reduces this to the signs of the coefficients of
explicit integer polynomials, which a program checks. It is the only part
of Theorem~\ref{thm:exact} that rests on a computation. The small margin
is convenient, not optimal.

\lead{Every value above eight ninths}
Let unit vectors $\lambda_i$ turn once as in Theorem~\ref{thm:ordered} and
put $p=Q\one$. Take positive $\rho_i$ such that
$\zeta_i=(-1)^{i-1}p_i\rho_i$ satisfies $\sum_i\zeta_i\lambda_i=0$. These
data come from a positive frame. To see this, complete $\lambda$ to a basis
$(\lambda,\mu)$ of the orthogonal complement of $p$ and $\zeta$, and choose
$f$ with $p^\T f=1$ and $\zeta^\T f=0$. The rows of $Z=(f,\lambda,\mu)$ have
the single relation $\zeta$, with alternating signs. All ordered
five-minors then have the same sign, and reversing one column of $\mu$
makes them positive if necessary. The target $p^\T Z=(1,0,0,0,0)$ is
interior, and the circle is its ordered disk. In \eqref{eq:inverse} only the
ratios of the $\rho_i$ matter. Any positive six-row frame is
carried to any other by positive row scaling and a change of basis. These
preserve shares and projections of the first kind, so each share found in
this way occurs for every frame.

First let the half gaps alternate between $\alpha$ and $\beta$ with
$\alpha+\beta=\pi/3$, and let all $\rho_i=1$. Both triangles are regular.
By symmetry one can take $h$ constant on odd and on even labels. With
$L=p_i/\gamma_i=4\sin\alpha\sin\beta$ the equations give $\chi=-2L/(L+2)$.
Here all $c_i(x_0)=1$, so $W=6$, $AB=1$ and $F=-3/16$. Hence
\begin{equation}\label{eq:examples}
 \so=\frac{4(L+2)}{3(L+3)}
    =\frac{4\cos\alpha\cos\beta}{(\cos\alpha+\cos\beta)^2}.
\end{equation}
As $\alpha$ decreases from $\pi/6$ to $0$ this takes all values from $1$
down to $8/9$, without reaching $8/9$. Next take the regular hexagon with
$\rho_i=a$ for odd and $\rho_i=b$ for even $i$. Now $\chi=-(a+b)/3$ and
\[
 F=-6\Big(\frac{ab}{a+b}\Big)^{5},\qquad W=\frac{3(a+b)}{a^3b^3},\qquad
 AB=\frac1{a^3b^3},\qquad
 \so=\Big(\frac{(a+b)^2}{4ab}\Big)^{2} .
\]
This takes all values from $1$ to infinity. This completes the proof of
Theorem~\ref{thm:exact}, apart from Appendix~\ref{sec:shapes}. \hfill$\square$

\begin{corollary}[More particles]\label{cor:more}
For every $n\ge6$ the best uniform lower bound for $\so$ lies between
$1/18$ and $8/9$.
\end{corollary}
\begin{proof}
It is enough to insert one particle with an arbitrarily small change of the
share. In the circle frame split the half gap between two rows as
$\delta_i=\delta'+\delta''$ and insert $Z_*=aZ_i+bZ_{i+1}$, where $a,b>0$
make $\lambda_*$ the unit vector at the new angle. The polytope $P$ does not
change. The columns $f,\lambda,\mu$ are all extended by the same rule. By the
redistribution formula of Section~\ref{sec:ellipse}, $Q$ sends such a column
to its old image with a zero in the new place. As $Q$ is symmetric,
$f^\T Q\one$, $\mu^\T Q\one$ and $\mu^\T Qw$ keep their values. So the circle
still solves \eqref{eq:marked}, and by \eqref{eq:circle} the share is
multiplied by
\[
 \frac{\cos\delta'\cos\delta''}{\cos(\delta'+\delta'')},
\]
which tends to one as $\delta'\to0$. The ordered maximal minors of the new
frame are nonnegative, but some vanish. Multiply the frame from the left by
the matrix with entries $e^{-(i-j)^2/\varepsilon}$. All minors of this matrix
are positive, so by Cauchy--Binet the product has positive maximal minors.
It tends to the frame as $\varepsilon\to0$. Interior targets and projections
of the first kind are open conditions, and since $\det M>0$ the implicit
function theorem makes the share continuous.
\end{proof}

Whether $8/9$ is the best bound for seven or more particles is open.

\section{Three poles meeting inside the positive region}\label{sec:triple}

The second question concerns the three terms that accompany the ordered
disk. Now vary the target while holding fixed a three-dimensional space of
linear functions on the frame \eqref{eq:Z}, called the \emph{flag}. Take
\begin{equation}\label{eq:flags}
 P_h=(\one,U-hR,V),\qquad
 \lambda_i=(U_i-hR_i-u+hr,V_i-v),\quad
 \mu_i=(H_i-\nu,R_i-r),\quad f_i=1 .
\end{equation}
For $|h|<1$ every ordered three-minor of $P_h$ is positive, by
substitution. The projected target lies inside the convex hexagon,
so this gives a projection of the first kind throughout the interior.
The change to the coordinates of Section~\ref{sec:setup} has determinant one.

\begin{theorem}\label{thm:triple}
For every $0<|h|<1$ there are strict interior targets where the three
other disks meet at a finite point of the pencil. Along every regular
approach to any of these targets the minimum absolute value of the six
nonempty proper subtotals of the three tends to infinity. Their full
sum, the ordered term and the full form extend real analytically.
These statements persist under small changes of the data.
\end{theorem}

Here and below a regular target has distinct simple finite roots on
the marked chart, with no zero denominator in the terms being used.
The statements concern the values on that open set and their extensions.

\lead{First a triple at infinity}
Take
\begin{equation}\label{eq:base}
       Y^0=\left(1,0,h/2,\frac{4h^2-2}{5-h^2},0\right),\qquad
       w^0=(a,b,b,a,c,c)^\T ,
\end{equation}
where $a=6(1+h^2)/(5-h^2)$,
$b=3(1+h)(8-3h-h^2)/(2(5-h^2))$ and $c=b(-h)$.
All are positive and $a+b+c=6$. Set
$e=36(3h^4-11h^2+16)>0$ and $D=(a+b)(b+c)(c+a)>0$.
Substitution into \eqref{eq:S} gives
\begin{equation}\label{eq:basecalc}
   E=e(6+x),\qquad O=e(6-x),\qquad S=-2eD x .
\end{equation}
The ordered disk has positive dependency and must be the simple
root at zero. The projective quartic has a triple root at infinity,
where the dependency $\epsilon$ pairs to zero with the lift.

Both conics here are smooth with distinct marks. The check
\data{triple.py} evaluates the fifteen brackets and all twenty
three-row determinants of $(\lambda,g)$ for each of $w^0,\epsilon$.
For the second, use $\epsilon$ in place of $c$ in $g$.
It removes powers of $h,1-h,1+h$ and uses exact real-root counts to
exclude zeros throughout $0<|h|<1$. A pair of lines could not contain
six such points. These open conditions hold also on the nearby roots.
They give regular marked coordinates at simple roots, since five
rows determine the smooth conic and the last incidence is transverse.

\lead{The target controls a whole cubic}
One has $s_4=-576h(u-hr)v$. The crucial determinant at $Y^0$, obtained
by expanding \eqref{eq:S}, is
\begin{equation}\label{eq:det}
 \det\frac{\partial(s_4,s_3,s_2)}{\partial(u,v,r)}
 =\frac{-322486272\,h^4(h^4-h^2+4)(128-87h^2+30h^4-7h^6)}
              {(5-h^2)^2}<0 .
\end{equation}
All the factors after the minus sign are positive for the stated tilts.
The ordered root $x_0$ is analytic near $Y^0$. Set $z=1/x$ and factor
\begin{equation}\label{eq:cubic}
 G(z)=z^4 S(1/z)=(1-x_0 z)b_3 H(z),\qquad
 H(z)=z^3+q_2z^2+q_1 z+q_0 .
\end{equation}
Here $b_0=s_4$, $b_j=s_{4-j}+x_0 b_{j-1}$ for $1\le j\le3$, and
$q_j=b_j/b_3$ for $j<3$. At the base $b_0=b_1=b_2=x_0=0$ and
$b_3=-2eD$. Thus the determinant for $(q_0,q_1,q_2)$ is
\eqref{eq:det} divided by $(-2eD)^3$. The inverse function theorem
makes the three coefficients and $\nu$ local coordinates inside the
strict region. In particular $H=(z-\eta)^3$ occurs for each sufficiently
small real $\eta\ne0$, at a target $Y_\eta$ with $\nu$ fixed. The triple
is now finite in $x$, at $1/\eta$. The construction persists with
parameters by the same inverse function theorem.

\lead{Six divergent subtotals}
At a root $S_x(1/z)=-z^{-2}G_z(z)$. The three terms in the normalization
of \eqref{eq:S} are therefore
\begin{equation}\label{eq:poles}
 t_i=\frac{z_i^4 L(Y,z_i)}{\prod_{j\ne i}(z_i-z_j)},\qquad
 L(Y,z)=-\frac{zE(1/z)}{z^3 A(1/z)(1-x_0 z)b_3},\quad i=1,2,3 .
\end{equation}
The product uses the other two roots of $H$. The function $L$ is
analytic near $(Y^0,0)$ with $L(Y^0,0)=1/(2D)>0$. At $Y_\eta$
each numerator tends to the same nonzero value and both gaps go to zero.
The three-term subtotal has the analytic extension
\begin{equation}\label{eq:contour}
 N(Y)=\frac1{2\pi\mathrm i}\oint\frac{z^4L(Y,z)}{H(z)}\,\dd z
\end{equation}
on a fixed small positive circle enclosing the three roots.
Each two-term sum is $N$ minus a divergent term. This proves
Theorem~\ref{thm:triple}, also for shares since $\Omega>0$.
No condition on how the subset is chosen was needed. \hfill$\square$

\lead{Two ways to see the cancellation}
Prescribe the real roots $\eta-d,\eta,\eta+d$ at fixed $\eta\ne0$.
As $d\to0$ the middle term has the opposite sign and twice the leading
magnitude of either neighbor,
\[
        d^2(t_1,t_2,t_3)\longrightarrow
            \frac{\eta^4 L(Y_\eta,\eta)}2\,(1,-2,1).
\]
At $\eta=0$ the numerator vanishes. This is why the triple at infinity
alone would not suffice.

A second path shows why shares need signs. At $Y^0$,
$N=0$ and $F=-3/(Dabc)$. At fixed $\nu$ take $H=z^3+qz+q^2$ with discriminant
$-q^3(4+27q)$.
On the circle in \eqref{eq:contour},
$z^4/H=z-q/z+O(q^2)$. The integral of $zL$ vanishes for each $Y$,
so $N=-q/(2D)+O(q^2)$ and
\begin{equation}\label{eq:cross}
          \so=1-N/F=1-\frac{abc}{6}q+O(q^2).
\end{equation}
The ordered share thus crosses one at $q=0$.

\section{Can the subset change with the target?}\label{sec:selection}

The pole test still allows a rule to take all three disks near a
collision, then switch to a smaller group elsewhere. To test that
possibility, give the rule all sixteen subsets, including the empty one.

\begin{theorem}[Differentiable subtotals]\label{thm:selection}
Fix the frame \eqref{eq:Z} and $h=1/2$ in \eqref{eq:flags}. Let a
complex-valued function on the strict interior be $C^1$ in the real
target coordinates. Suppose that on a dense open set of regular targets
it equals the sum of some subset of the four signed terms, possibly
a different subset at each target. Then it equals one of
\begin{equation}\label{eq:menu}
                  0,\qquad \To,\qquad \Omega-\To,\qquad \Omega
\end{equation}
throughout the interior. The conclusion holds for all but at most
finitely many $0<|h|<1$, and in a neighborhood of each flag covered
by the test below. It holds equally for shares after dividing by $\Omega$.
\end{theorem}

All four functions in \eqref{eq:menu} are analytic. Continuity alone
permits more, for example $\min(\so,1)$ for shares by \eqref{eq:cross}.
The only allowed operation here is to retain or omit a term with its
given coefficient.

\lead{How an equality propagates}
Use the reduced normalization of \eqref{eq:fan6} for all four terms.
Write $t_0=\To/(-12^5/48)$ and $N=F-t_0$. A \emph{chamber} is a
component of the strict interior where $s_4\ne0$. For the tilted family
there are four, distinguished by the signs of $\xi=u-hr$ and $v$.

\begin{lemma}\label{lem:prop}
For a flag passing the test of Appendix~\ref{sec:lines}, if a selection
as in Theorem~\ref{thm:selection} agrees with an analytic function on
an open subset of a connected open region in one chamber, it agrees
with that function throughout the region.
\end{lemma}
\begin{proof}
The test gives three facts along a generic affine line within a chamber.
At simple roots the terms extend analytically. Different subsets have
only isolated ties, and their differences vanish simply there. At each
fold two terms have opposite poles, while the eight bounded choices
have pairwise distinct limits and extend analytically across it.

Agreement with one of the sixteen values extends from the dense open
set to every regular target by continuity and a constant-subset
subsequence in a local labeling. The algebraic exclusions on a generic
line are finite. Thus between ties and folds a single choice is used.
A change at a tie would change the derivative. At a fold continuity
forces the same bounded analytic extension on both sides. The selection
is therefore analytic along each such line.

In an open ball meeting the subset of agreement in an open set, take
segments from that set to any small ball of endpoints. The map from
a pair of endpoints to starting point and velocity is invertible
linear. Consequently generic segments are dense among these pairs.
The one-variable identity theorem gives agreement on their lengths,
and continuity gives it on the whole ball. A chain of balls suffices.
\end{proof}

\lead{The side $hv>0$}
Near $Y^0$ the signs of $q_0$ in \eqref{eq:cubic} reach both chambers
on this side. Indeed $s_4=b_3q_0$ and $b_3<0$. Choose the two finite
triple collisions $Y_\eta$ of opposite signs of $\eta$ from
Section~\ref{sec:triple}. They lie in different chambers, since
$q_0=-\eta^3$ there.
Local boundedness near each forces the selection to use only
$0,t_0,N,F$ there. They are distinct as analytic germs by
\eqref{eq:cross} and $F(Y^0)\ne0$. Away from ties a single one
holds on a ball, hence throughout that chamber by Lemma~\ref{lem:prop}.

At $H=z(z^2-d^2)$ for small $d>0$, the middle term is zero and
the two outer terms are small and positive by \eqref{eq:poles}.
The ordered term stays negative and bounded away from zero. Thus
the four candidate values are distinct on this crossing of $s_4=0$.
Continuity makes both chambers choose the same function, say $B_*$.

\lead{Crossing into the two remaining chambers}
Fix $\sigma=\pm1$ and a sufficiently small $\varepsilon>0$. Follow
the interior path
\begin{equation}\label{eq:foldpath}
   \nu=r=0,\qquad u=\sigma\varepsilon,\qquad
   v=-p\,\varepsilon^2/h,\qquad 0\le p\le1/4 .
\end{equation}
At $u=v=\nu=r=0$ one has $S=-73728x$ and $E=576(x+6)$.
Thus the reciprocal factorization and \eqref{eq:poles} apply again
with $L>0$ at the center. No submersion is needed here. With
$z=\sigma\varepsilon y$, expansion gives
\begin{equation}\label{eq:scaled}
 -\frac{G(\sigma\varepsilon y)}{576\sigma\varepsilon^3}
      =128y^3-(2+4p)y-p+O(\varepsilon).
\end{equation}
The error has analytic coefficients near the compact parameter interval.
Dividing out $1-x_0\sigma\varepsilon y$, a unit for bounded $y$,
leaves a cubic converging coefficientwise, with derivatives, to the
one displayed.

At $p=0$ the limiting roots are $-1/8,0,1/8$. For small $\varepsilon$
the middle root is still exactly zero since $s_4=0$. Its term $t_z$
is analytic here and vanishes to fourth order at the crossing, by
\eqref{eq:poles} and the simple zero of $s_4$ along the path. Both
outer terms are positive of order $\varepsilon^2$. The magnitude of
the negative ordered term exceeds their sum.

Consequently $B_*$ fixes whether the ordered term is used and requires
both small positive terms or neither at this crossing. Only the zero
term can change membership. In a sufficiently small half-ball on the
new side, all other choices stay separated. The two possible functions
are $B_*$ and $B_*+t_z$ if this term was omitted, or $B_*$ and
$B_*-t_z$ if included. They differ throughout that half-ball. By
continuity only one is used there.

\begin{center}
\includegraphics[width=.98\linewidth]{fold.pdf}
\captionof{figure}{\textbf{The term that could switch.}
The path enters either lower chamber, shown for $h>0$. The graph
plots the real roots of the limiting cubic in \eqref{eq:scaled}.
The root leaving zero meets the lower root at the fold. Its term,
initially zero to fourth order, becomes unbounded. The left panel is
schematic. In the right panel the fold is at $p\simeq0.13903$.}
\label{fig:fold}
\end{center}

\lead{Why the derivative test needs the interior}
Along a short segment across $p=0$ the reduced formula allows one
to add or drop $t_z$ with three continuous derivatives. A test
confined to that segment would miss the obstruction. Inside the new
chamber the branch can be followed up to the meeting in Figure~\ref{fig:fold}.

\lead{A fold rules out the switch}
The limiting cubic has discriminant $4096(8p^3-96p^2+6p+1)$.
It has just one zero on $[0,1/4]$, simple and interior, since the
factor in parentheses first increases and then decreases to a negative
value. The branch from zero moves left initially and no root is zero
for $p>0$. The positive root stays simple because the positive critical
point has negative value. Hence the two negative roots meet.

For small fixed $\varepsilon$ the simple fold persists with this pair,
by the implicit function theorem and compactness off a neighborhood
of the fold. Both reciprocal roots are nonzero at the meeting. The
single gap in \eqref{eq:poles} makes $|t_z|$ tend to infinity. If the
selection were $B_*\pm t_z$ on the initial half-ball, Lemma~\ref{lem:prop}
would continue this equality in overlapping balls up to the fold.
The branch is analytic along the path before the fold by
\eqref{eq:poles}. Divergence contradicts continuity. This forces $B_*$
on a ball and then on the whole chamber. Both choices of $\sigma$ work.
Continuity extends the conclusion across the walls.

\lead{The flags covered}
The polynomial test in Appendix~\ref{sec:lines} succeeds at $h=1/2$.
The same test line works outside a finite set of tilts by nonvanishing
of finitely many polynomials. The real arguments above apply for
each $0<|h|<1$. No exceptional list is asserted.

For stability under general perturbations, normalize the external rows
again as in \eqref{eq:Z}. Use a nearby basis $P_0,P_1,P_2$ of the flag
with $P_0>0$ on the rows. In the affine slice $P_0(Y)=1$ let
$\xi'=P_1(Y)$, $v'=P_2(Y)$. In the original target chart use the
ratios to $P_0(Y)$ for these same coordinates. Take the columns
$P_1-\xi'P_0,P_2-v'P_0$ as $\lambda$. In the original chart multiply
all brackets by $P_0(Y)$ to make them affine in the target.
The common factor cancels in \eqref{eq:S} since $E,O$ are quadratic
in brackets. After dividing $s_4$ by that common squared factor, the
wall equation is quadratic in $(\xi',v')$ and close to $-576h\,\xi'v'$.
Its quadratic part remains indefinite. Translating to its critical
point and using its two real linear factors puts the wall in the form
$X V=d$, with $(X,V)$ close to $(\xi',v')$ and $d$ small.

Fix the two finite triples and the intervening crossing before
perturbing. The coefficient coordinates persist, as do the separated
choices at the crossing. Likewise fix a small $\varepsilon$ for each
path \eqref{eq:foldpath}. Extend the path a little to negative $p$ so
that the initial transverse crossing remains on it. The single fold,
its prescribed pair, and the separation of choices at the initial
crossing persist. A compact path in each old chamber on the incoming
side joins the test ball near its triple to a point just before the
crossing. These paths stay away from the walls under small perturbation.
The argument therefore fixes $B_*$ on an interior ball in each of
the four old sign regions, away from the axes.

There is no additional component. The target domain in the new affine
slice is convex and contains an interior point with $X=V=0$.
For $d>0$ the part $XV<d$ is star-shaped about that point, while
$XV>d$ has two convex pieces, one in each equal-sign quadrant, by
convexity of $d/X$ for $X>0$ and reflection. For $d<0$ reflect one
axis. For $d=0$ the four regions are convex. Each component thus contains
one of the test balls. The generic line test remains valid by openness,
so propagation finishes the proof of Theorem~\ref{thm:selection}.
\hfill$\square$

\topic{What the two results leave open}
The bounds ask how much the ordered disk must carry. The subtotal
theorem asks which groups are regular. Neither supplies a choice of
complex integration cycle. The best bound for seven or more particles, the
exceptional projections at six points, and the differentiable subtotal
problem at seven points remain open here.

\clearpage
\appendix
\section{The signed determinant and its sum}\label{sec:trace}

Here are details proving Proposition~\ref{prop:sum}. They fix the sign
as well as the normalization. Work over $\C$ with generic projected
rows. All $\lambda$ directions are distinct. The equalities for the
sum extend as rational identities.

\subsection{The surface and its poles}
Let $X\subset\bP^{n-1}$ be the locus of $[u]$ for which $u_i^2$ are
evaluations of a binary quadratic $B$ on $\lambda_i$. Its squaring map
to the plane of $B$ is finite and onto. Eliminating $B$ gives $n-3$
diagonal quadrics. They cut out a smooth complete intersection since
a dependence of their gradients would give a relation among evaluation
functionals supported where $u_i=0$. There are at most two such
indices, and the two evaluations are independent. The surface is
irreducible. After dividing by one evaluation, the other $n-1$ ratios
have independent square classes by their orders at their own distinct
lines in the plane. Thus the generic fiber is a field extension of
degree $2^{n-1}$, and finiteness excludes any additional surface component.

Over $\det B=0$ stand the lines
$L_\sigma=\{u_i=\sigma_i\lambda_i b\}$ for signs up to overall reversal.
They have multiplicity one at their general points, where squaring is
unramified. Write $L=\bP(\ker Q)$ for the constant-sign line. As
$\mu$ varies, the two equations $\ell_j=0$ are independent general
hyperplanes through $L$. After removing $L$ their divisors $D_j$ have
class $H-L$ for the hyperplane class $H$. This system is basepoint
free since the ambient equations of $L$ generate its ideal on $X$ and
$L$ is Cartier. Adjunction gives $K_X=(n-6)H$ and $L^2=4-n$.
Bertini's theorem and basepoint freedom give a transverse intersection
avoiding the sign lines and any fixed proper closed subset, of size
\[
              (H-L)^2=2^{n-3}-n+2.
\]
A smooth conic in the marked description missed by completing the
square would have zero quadratic coefficient on the third column.
The direct inverse below excludes this case generically.

The trace $\cT$ is polynomial in $u,B$. The off-diagonal parts $N_i$
of the matrices obey $N_iN_j+N_jN_i=2B[i,j]I$, where
$B[i,j]=\lambda_i B\lambda_j^\T$. Odd products have zero trace and
moving the first factor through an even product reduces its trace to
shorter ones by cyclicity. In particular the expression is independent
of the factorization. Rank-one multiplication gives
\begin{equation}\label{eq:pair}
 \cT^2=\prod_i 2(u_i u_{i+1}+B[i,i+1]),\qquad
 u_i^2u_j^2-B[i,j]^2=(\det B)\ang{i}{j}^{\,2}.
\end{equation}
Indeed reversal preserves the trace since transposition conjugates
each matrix by the exchange matrix. Pair the contractions in the
forward and reverse products.

The form \eqref{eq:form} descends to $X$. It has weight zero for the
scaling in \eqref{eq:surface}, and $DB$ kills the radial direction.
The pullback of $DB$ cancels each $u_i$ in the denominator at a
branch divisor, locally by $\dd(u_i^2)=2u_i\,\dd u_i$. If a sign list
has $r$ cyclic changes, \eqref{eq:pair} gives order $r/2-2$ for
$\cT/(\det B)^2$ on its line. On $L$ the fourth power of $\kappa$
cancels both the double pole and the two copies of $L$ in the
denominators. Thus only $D_1,D_2$ and the lines with two changes
can carry poles, all simple. Divisor orders suffice on a smooth surface.

\subsection{From the lines to the fan}
Take the residue on the smooth compact curve $D_1$. On a two-change
line with a singleton block the one hyperplane intersection has
already been used at $L$, so $D_1$ misses it. If both blocks have at
least two indices the line is disjoint from $L$, by independence of
any two $\lambda$ directions. Then $D_1$ meets it transversely once,
away from all other lines and $D_2$ for generic data. The residue
theorem on $D_1$ identifies the sum at $D_2$ with the negative of
the sum on these remaining lines.

In the chart $a=1$ of \eqref{eq:form} use $x=b$, $q=d-x^2=\det B$
and write $\lambda_i=(l_i,r_i)$, $v_i=l_i+xr_i$. Along a sign line
$u_i=\sigma_i v_i+O(q)$. Put $q=-s^2$ temporarily and take the
factors $v_i\pm s r_i$. For $a_i=(v_i+s r_i)/u_i$,
\[
       \frac{\cT}{\prod_i u_i}=\prod_i(1+a_{i+1}/a_i).
\]
At a change after $i$ the factor starts with $-s e_i/(v_i v_{i+1})$.
The others start with 2. For changes after $i,j$ write
$J=(i,i+1,j,j+1)$ in cyclic order, $[J]=\det z_J$. The coefficient
of $\dd x\wedge\dd q/q$ is
\[
             \frac{e_i e_j}{4\prod_{a\in J}v_a}
                     \frac{\kappa^4}{\ell_1\ell_2}.
\]
Here $q$ is the local parameter. The auxiliary $s$ only expands a
polynomial. On this line $c=Qu$ is supported on $J$ with
\[
        c_J=2\sigma_i(-v_{i+1}/e_i,\ v_i/e_i,\
                              v_{j+1}/e_j,\ -v_j/e_j).
\]
Write $\ell_1=A_0+A_1 x$, $\ell_2=B_0+B_1 x$. Then
$A_0B_1-A_1B_0=4[J]/(e_i e_j)$. Indeed, let $M_i$ interpolate
$\lambda^\T\mapsto\mu^\T$ at $i,i+1$ and define $M_j$ likewise.
The two entries of $\ell$ are $2\sigma_i(M_i-M_j)(-x,1)^\T$ and
block elimination gives $[J]=e_i e_j\det(M_i-M_j)$.
At $x_*=-A_0/A_1$ the negative residue contributes
$-1/(A_1\ell_2(x_*))=1/(A_0B_1-A_1B_0)$. Thus the contribution is
\begin{equation}\label{eq:facet}
                 \frac{(c^\T f)^4}{[J]\prod_{a\in J}c_a},
\end{equation}
where $c$ at $x_*$ is any nonzero dependency of
$(\lambda,\mu_1)_J$. Each unordered pair of disjoint cyclic edges
occurs exactly once.

For comparison the fan expression for \eqref{eq:vol} is
\begin{equation}\label{eq:fan}
 \Omega_z(f)=
 \sum_{I=(1,i,i+1,j,j+1)}
       \frac{(b_I^\T f)^4}{\prod_{a\in I} b_{I,a}},
 \qquad 2\le i,\quad i+2\le j\le n-1 ,
\end{equation}
where $b_I$ lists the cofactors of $z_I$ starting with a positive
sign. Indeed the facets of a cyclic four-polytope are the two
disjoint cyclic pairs, by the alternating determinant test. Coning
those missing 1 to 1 gives the fan. Each term is the oriented simplex
formula \cite{ABL} since $b_I^\T f=\det Z_I$.

For one simplex put $b=b_I$ and choose a second dependency $d$ of
$(\lambda,\mu_1)_I$ with $d^\T\mu_2=1$. Use the residue theorem on
\[
         \frac{((b+t d)^\T f)^4\,\dd t}
              {t\prod_{a\in I}(b_a+t d_a)} .
\]
The term at zero is the simplex term. For general $d$ infinity is
regular, and at the zero in slot $k$, counting from zero, the
negative residue is \eqref{eq:facet} for the ordered deletion times
$(-1)^k$. Indeed $b_k=(-1)^k[I\setminus k]$.
These are precisely the oriented boundary signs. Interior faces
cancel in pairs. The facets missing 1 have the displayed order.
A surviving facet $(1,2,j,j+1)$ has positive sign, while
$(1,i,i+1,n)$ has negative sign, becoming positive in the order
$(i,i+1,n,1)$. This recovers the sum over lines and proves the
normalization of the trace.

\subsection{Comparison with a marked Jacobian}\label{sec:jac}
For this calculation only, use indices $0,1,\ldots,s,N$ with
$s=n-2$, $N=n-1$. Set $\alpha=\ang{0}{N}$ and
$\mathcal E=\prod_{i=0}^{s} e_i$ without the wrap.
Fix $y_0=0$, $t_0=1$, $y_1=1$, $y_N=\infty$, $t_N=v$,
$\gamma=1/v$. The equations after solving at the endpoints are
\[
 t_i(\lambda_0+y_i K+\gamma y_i^2\lambda_N)-\lambda_i=0
 \quad(1\le i\le s),\qquad
 \ell(h)=0,\quad h_i=t_i y_i,\quad h_0=h_N=0 .
\]
Take their Jacobian $J'$ in the written order, with columns the free
marks, logarithmic weights $t_1,\ldots,t_s,v$, then the two entries
of $K$. The signed marked term in this gauge is
\begin{equation}\label{eq:markedterm}
 (-1)^{\binom{s-1}{2}}\frac{\mathcal E}{\alpha}
       \frac{\kappa(h)^4}{P J'},\qquad
             P=\prod_{i=0}^{s-1}(y_{i+1}-y_i).
\end{equation}
For clarity the full convention uses a $2\times3$ covering matrix
$R$ in row order, following the same free marks and logarithmic
weights. Take the Jacobian $J$ of $\lambda_i^\T-RD_i^\T$ in label
order, followed by $\ell(h)$. The signed factor before $\kappa(h)^4$
is
\[
       (-1)^{\binom{s-1}{2}}\,
       \frac{\prod_{i=0}^{N} e_i}{P\,J\,(\det(R_1,R_3))^2},
\]
where $R_1,R_3$ are its endpoint columns and $e_N=-\alpha$.
Reversing both scalar residuals at each label has positive sign.
Grouping the six covering coefficients by column has sign $(-1)^3$.
Eliminating the endpoint equations then gives $J=-v^2 J'$.
As $\det(R_1,R_3)=\alpha/v$ this yields \eqref{eq:markedterm}.

Write $\lambda_i=l_i\lambda_0+r_i\lambda_N$ and
$K=A\lambda_0+B\lambda_N$. With $m=AB-\gamma$ put
\[
 u_0=-B/(2m),\quad u_N=-A/(2m),\quad
 u_i=h_i+u_0 l_i+u_N r_i,\quad \nu=u_0u_N-1/(2m).
\]
In this endpoint basis the binary form has diagonal $u_0^2,u_N^2$,
off-diagonal $\nu$ and determinant $\Delta=\gamma/(4m^3)$.
A direct identity is
\begin{align*}
 W_i&=(l_i-Ah_i)(r_i-Bh_i)-\gamma h_i^2=m F_i,\\
 F_i&=u_i^2-l_i^2u_0^2-2l_i r_i\nu-r_i^2 u_N^2.
\end{align*}
Conversely off $\Delta=0$ put $m=1/(2(u_0u_N-\nu))$ and recover
$A,B,\gamma,h_i$, then $t_i=l_i-Ah_i$, $y_i=h_i/t_i$.
No interior $h_i$ can vanish by $l_i r_i\ne0$ and $W_i=0$, hence
also $t_i\ne0$. The marks are distinct since the directions are.
Scaling $u$ fixes $y_1=1$ uniquely. If $m=0$ the equations would give
$h_i=l_i r_i/(A r_i+B l_i)$, a projective family of dimension at most
one. The two generic linear conditions $\ell=0$ miss it.

Let $\mathcal J$ be the determinant with the following columns and rows,
\[
 \begin{array}{rl}
 \text{columns}& u_1,\ldots,u_s,u_0,u_N,\nu ,\\
 \text{rows}& \dd u_0/u_0,\dd F_1,\ldots,\dd F_s,\dd\ell_1,\dd\ell_2.
 \end{array}
\]
The first row pairs to one with the radial vector of weights
$(1,\ldots,1,2)$. In the endpoint basis the factor
$DB/(\det B)^2$ acquires the multiplier $\alpha$ on expressing the
original form in those coordinates. Setting $\dd u_0=0$ gives
$DB=-2u_0^2u_N\,\dd u_N\wedge\dd\nu$ in that basis. Eliminating
the interior $u_i$ and moving the $u_0$ column to the front shows
that \eqref{eq:form} gives
\begin{equation}\label{eq:J}
             \frac{(-1)^s\alpha}{2}
                  \frac{\cT\,\kappa^4}{\Delta^2\,\mathcal J}.
\end{equation}

To evaluate $J'$, use endpoint coordinates for the spinor equations
and change the weight and covering variables to
$(h_1,\ldots,h_s,\gamma,A,B)$. The factor is
$-\alpha^{s-1}\gamma\prod_{i=1}^s h_i$. Move the first scalar
equations for $i=2,\ldots,s$ to the front, with
$\sum_{i=2}^s i$ transpositions. Eliminating $y_i$ gives a pivot
$-h_i/y_i^2$ and a second residual $-W_i/(l_i-Ah_i)$, together
contributing $1/y_i$. At $i=1$ the residuals are
$D_*=h_1(A+1)-l_1$ and $-W_1/h_1$ modulo the first.
The last change $(\gamma,A,B)\mapsto(u_0,u_N,\nu)$ has determinant
$1/(8m^4)$. Each $W_i$ contributes $m$, and on the radial direction
$\dd D_*$ takes the value $t_1$. Hence
\[
 J'=(-1)^{\binom{s-1}{2}}\alpha^{s-1}\gamma
            \Big(\prod_{i=1}^s t_i\Big)\frac{m^{s-4}}8\mathcal J .
\]
Finally $u_i u_j-B[i,j]=\gamma t_i t_j [ij]_y^2/(2m)$,
where $[ij]_y=y_j-y_i$ for finite marks and $[iN]_y=1$.
Substitution in \eqref{eq:pair} gives, up to sign,
\[
             \cT=\frac{(-1)^s\gamma\mathcal E}
             {\alpha^{s+1}m^{s+2}P\prod_{i=1}^s t_i}.
\]
The sign is constant as a rational identity in free marked data.
At $A=B=0$ use $L_i=l_i$, $R_i=r_i/\gamma$. The finite matrices
are $t_i(1,y_i)^\T(y_i,1)$ and the last is $v(0,1)^\T(1,0)$,
fixing the displayed sign. Inserting these identities into
\eqref{eq:markedterm} gives \eqref{eq:J}. This completes the
termwise comparison. \hfill$\square$

\subsection{A direct check at six points}\label{sec:direct}
A useful way to compare \eqref{eq:form} with \eqref{eq:S} bypasses
both sums. Use a homogeneous representative of the binary form, so
that its three entries are free coordinates before dividing by scale.
At a regular disk with nonzero heights and lift pairing put
\[
 J_B=\det\frac{\partial(\kappa,\ell_1,\ell_2)}
                    {\partial(B_{11},B_{12},B_{22})},\qquad
 \nabla_B u_i=\frac{(l_i^2,2l_i r_i,r_i^2)}{2u_i},
 \qquad \lambda_i=(l_i,r_i)
\]
in the original spinor coordinates. Contract the three differentials
with the radial vector in $B$. At a solution it differentiates
$\kappa$ to $\kappa/2$ and kills both $\ell_j$. Consequently
\begin{equation}\label{eq:direct}
             T=-\frac{\cT\,\kappa^5}
             {2^{n+1}(\det B)^2\,(\prod_i u_i)\,J_B}.
\end{equation}
This version is convenient because no mark needs to be chosen to fix
the scale.

The check \data{pencil.py} works in $\mathbb Q[x]/(S)$ with a
squarefree quartic. It fits the first five rows $(\lambda_i,g_i)$ to
the equation $g_i^2=\lambda_i B_0\lambda_i^\T+2g_i\lambda_i b$,
checks the sixth and completes the square,
\[
              u=g-\lambda b,\qquad B=B_0+b b^\T .
\]
It tests $Qu=12c$ and $\kappa=144$, computes the trace by the
anticommutator recursion, and compares \eqref{eq:direct} directly
with $-(12^5/48)E/(A S_x)$. Every denominator is inverted by a
polynomial gcd. Equality in the quotient checks the four roots at once
without comparing numerical root labels. This is a finite check of
the signs and scales in two descriptions of the same disk.

\section{The angular estimate}\label{sec:angle}

Here is the proof of Lemma~\ref{lem:angle}, which says that
$|K|\le48\,C\tau$. Call the two largest half gaps $\delta_1,\delta_j$ after a
cyclic shift. Set $\omega=\pi-\delta_1-\delta_j$, $\phi=2\omega$.
Area is unchanged if we work with $-q_i$ instead of $q_i^0$.
They lie in the disk of radius three. This alone is ineffective when
the two largest gaps both approach a half turn.

\topic{A bound on the area of the hull}
Suppose first $\phi\le\pi/2+1/4$. All the doubled directions $w_i$ lie
on one arc of length at most $2\phi$ in a suitable lift of their angles.
Indeed put $\theta_2=0$, $\epsilon_a=\pi/2-\delta_a$ for $a=1,j$ and
$b=\sum_{2\le i<j}\delta_i$. The two runs of doubled angles lie in
\[
            [0,4b],\qquad [4b-4\epsilon_j,4\epsilon_1].
\]
The span of their union is at most $4\omega$ since
$\epsilon_1+\epsilon_j=\omega$. For edges other than $1,j$ the
midpoint of the lifted angles gives $m_i$. For edges $1,j$ it gives
$-m_i$. Rotate to put the arc in $[-\phi,\phi]$.

\begin{center}
\includegraphics[width=.97\linewidth]{hull.pdf}
\captionof{figure}{\textbf{The angular estimate.}
The doubled directions fall on one arc. Ordinary edges give points in
the circular segment on the right. For either of the two large gaps the
midpoint changes sign. A trapezoid controls how far those points can
enlarge the hull. The dashed line is the chord $x=3\cos\phi$.}
\label{fig:hull}
\end{center}

By \eqref{eq:q} the hull lies in the convex hull of endpoint vectors
$w_i+2m_i,w_{i+1}+2m_i$ over all edges. Put $c=\cos\phi$. For ordinary
edges these vectors lie in the circular segment $x\ge3c$ of the
radius-three disk. For the two exceptional edges a vector has the form
\[
          e^{\mathrm i\alpha}-2e^{\mathrm i(\alpha+\beta)/2},
          \qquad -\phi\le\alpha,\beta\le\phi.
\]
Its first coordinate is at least $c-2$. For $\phi\le\pi/2$ the absolute
second coordinate is at most $3\sin(\phi/3)\le(3/2)\sin\phi$. Indeed
$2\sin((\alpha+\beta)/2)-\sin\alpha$ is largest at $\beta=\phi$ and
then at $\alpha=-\phi/3$. Use symmetry for its negative.

Let $\phi\le\pi/2$. Draw the two oblique lines through the points
$(c-2,\pm\frac32\sin\phi)$ and $(3c,\pm3\sin\phi)$. The hull lies in the
disk, in the half-plane $x\ge c-2$ and between these lines. Left of the chord
$x=3c$ this region is a trapezoid of width $2(1+c)$, and right of it at most
the circular segment. Hence
\begin{equation}\label{eq:cap}
  |K|\le9(\phi-c\sin\phi)+9(1+c)\sin\phi
          =9(\phi+\sin\phi).
\end{equation}
Here $C\tau\ge\sin\omega\cos\omega=\sin\phi/2$. To see this, keep only the two
largest tangents in $\tau$. The remaining cosines multiply to at least
$\cos\omega$, because their angles add to $\omega\le\pi/4$. Since $\phi/\sin\phi\le\pi/2$, the ratio
$|K|/(C\tau)$ is at most $18(1+\pi/2)<48$.

If $\phi=\pi/2+t$ with $0\le t\le1/4$, the exceptional half height is still
at most $3\sin(\phi/3)$. This is at most $3/2+3t$, with equality at $t=0$,
since it grows with slope at most one. Use half height $3$ at the chord. The same trapezoid argument gives
\begin{align}
 |K| &\le9(\phi-c\sin\phi)+2(1+c)(9/2+3t) \notag\\
     &\le 9\pi/2+18t+(1-\sin t)(9+6t)<24+16t . \label{eq:mid}
\end{align}
The last inequality uses $\sin t\ge(8/9)t$.

\topic{A bound on the product of cosines times the sum of tangents}
For $\phi\ge\pi/2$ put $t=\min(\phi-\pi/2,1/4)$,
$W=\pi/4+t/2$ and $b_0=\pi/2-W$. Then $\delta_1+\delta_j\le\pi-W$.
We claim
\begin{equation}\label{eq:major}
               C\tau\ge\sin^2 W\sin(2W)
                       =\tfrac12(1+\sin t)\cos t .
\end{equation}
Moving mass from a smaller angle to a larger one up to $\pi/2$ can
only reduce $C\tau$. For the two angles $a,b$ being changed, their
part of the expression is $C'(\sin(a+b)+\tau'\cos a\cos b)$, where
primes refer to the other angles. Values at $\pi/2$ are by continuity.
Thus an upper bound on every decreasing partial sum, realized by a
single list, gives a lower bound on $C\tau$ by majorization.

Let $y=\delta_j$ be the second largest angle. The following lists,
padded by zeros, dominate all the decreasing partial sums in their
respective ranges. Each list has total $\pi$.
\[
\begin{array}{ll}
 y\le b_0 &(\pi/2,b_0,b_0,\pi/2-2b_0),\\
 b_0\le y\le W &(\pi-W-y,y,y,W-y),\\
 W\le y &(\pi-2W,W,W).
\end{array}
\]
For the middle list the first two partial sums use the constraint
$\delta_1+y\le\pi-W$, and the third adds at most $y$. In the last
list $\delta_1\le\pi-2W$. The lists are sorted since $W\le\pi/3$.
The first and last yield the right side of \eqref{eq:major}. The middle
yields $\sin^2 W\sin(2y)$, at least as large.

For $0\le t\le1/4$ one has $(1+\sin t)\cos t\ge1+3t/4$, for instance
by $\sin t\ge t-t^3/6$ and $\cos t\ge1-t^2/2$. Thus $48C\tau\ge24+18t$.
This covers \eqref{eq:mid}. When $\phi\ge\pi/2+1/4$ it gives at least
$28.5>9\pi$, covering the entire disk. \hfill$\square$

\section{Directions that are not a star}\label{sec:shapes}

Here is the proof of Proposition~\ref{prop:shapes}. Work in the circle frame
and assume first that no two of the directions $\lambda_i$ are parallel or
opposite. Write $|\rho|=\sum_i\rho_i$. Inserting $c_i=1/\rho_i$ into
\eqref{eq:inverse} gives
\begin{equation}\label{eq:rho}
 \frac1{\so}=\big(|\rho|+\chi\big)\,\frac{\mathcal N}{\mathcal P},\qquad
 \frac{\mathcal N}{\mathcal P}=\sum_{i\ \mathrm{even}}
 \frac{\rho_i^4}{\prod_{j\ \mathrm{odd}}(\rho_i+\rho_j)
       \prod_{j\ne i\ \mathrm{even}}(\rho_i-\rho_j)} ,
\end{equation}
where $\mathcal P$ is the product of the nine sums $\rho_i+\rho_j$ with $i$
odd and $j$ even. The differences cancel, and $\mathcal N$ is a polynomial
with positive integer coefficients. The directions enter only through $\chi$, which is a linear
function of $\rho$ by \eqref{eq:h} and \eqref{eq:chi}.

\lead{Six variables for the directions}
Since $\ang{i-1}{i+1}=\sin2(\delta_{i-1}+\delta_i)$, some sum
$\delta_{i-1}+\delta_i$ is at least $\pi/2$ when the configuration is not a
star. Relabel cyclically so that $\delta_6+\delta_1$ is the largest sum. A
shift by one exchanges odd and even labels, which does not change the share.
Assume first that this sum exceeds $\pi/2$. Turn the circle so that
$\theta_2=0$. Then the half angles $\theta_i/2$ of
$\lambda_2,\ldots,\lambda_6$ lie in $[0,\pi/2)$. The half angle
$\pi/2-\delta_1$ of the opposite direction $-\lambda_1$ lies strictly between
the first and the last of them, since $\delta_1,\delta_6<\pi/2$. After a reflection it
is in the first of the four gaps (\emph{edge}) or in the second
(\emph{inner}). The tangents of the six half angles in increasing order are
\[
 0,\quad \frac sz,\quad \frac{s+t}z,\quad \frac{s+t+u}z,\quad
 \frac{s+t+u+v}z,\quad \frac{s+t+u+v+w}z
 \qquad(s,t,u,v,w,z>0).
\]
In the edge case $\delta_6+\delta_1\ge\delta_1+\delta_2$ means
$t(t+u+v+w)\le s^2+z^2$. We use only $tw\le s^2+z^2$.

Every sine and cosine of a sum of half gaps is the determinant or the inner
product of two vectors with these polynomial entries, divided by their
lengths. The quantities in \eqref{eq:h} and \eqref{eq:chi} are built from
such sines and cosines. Up to positive factors they all become polynomials
in the six variables with integer coefficients.

\lead{The cone of weights}
For fixed directions the vectors $\rho\ge0$ with
$\sum_i(-1)^{i-1}p_i\rho_i\lambda_i=0$ form a cone. Each extreme ray has
exactly three nonzero entries. They stand at labels $i<j<k$ for which
$\ang jk,\ang ki,\ang ij$ have the signs of $(-1)^i,(-1)^j,(-1)^k$, up to a
common factor. These triples are
\[
\begin{array}{r@{\quad}cccccccc}
 &0&1&2&3&4&5&6&7\\[2pt]
 \text{inner}&123&135&156&234&236&256&345&456\\
 \text{edge} &134&136&156&234&236&256&345&456
\end{array}
\]
We refer to the rays by the numbers in the top line.

\lead{Two inequalities}
Let $\Phi(\rho)$ be a quadratic form and $\Lambda(\rho)$ a linear form with
integer coefficients, those of $\Lambda$ positive. Suppose that
\begin{align}
 &\Phi-\chi\,\Lambda\ \ge0
   \quad\text{on a cone spanned by some of the rays,}\label{eq:first}\\
 &\big(50000(9\mathcal P-8|\rho|\,\mathcal N)-\mathcal P\big)\Lambda
   -400000\,\mathcal N\,\Phi\ \ge0
   \quad\text{for all }\rho\ge0 .\label{eq:second}
\end{align}
Then $\chi\le\Phi/\Lambda$ on this cone. Divide \eqref{eq:second} by
$50000\,\mathcal P\Lambda$ and use \eqref{eq:rho} to get
$8/\so\le9-1/50000$, which is the claim. The left side of \eqref{eq:first} is a
quadratic form. It is nonnegative on the cone if its symmetric bilinear form
is nonnegative at every pair of the spanning rays, including equal pairs.

\begin{center}
\small\setlength{\tabcolsep}{7pt}\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllrrr@{}}
\toprule
Region & Rays & Further condition & Pairs & Ends for \eqref{eq:first}
 & Ends for \eqref{eq:second}\\
\midrule
inner A&0, 1, 2, 6, 7   &&15&148&130\\
inner B&0, 3, 6, 7      &&10& 93&153\\
inner C&0, 2, 3, 4, 5, 7&&21& 21& 56\\
edge, small&all&$7tw\le s^2+z^2$             &36& 85&216\\
edge, large&all&$s^2+z^2\le7tw\le7(s^2+z^2)$&36&131& 70\\
\bottomrule
\end{tabular*}
\captionof{table}{\textbf{Five pairs of forms.}
The last two columns count the polynomials whose coefficients are checked at
the end.}
\label{tab:shapes}
\end{center}

Five pairs $(\Phi,\Lambda)$ are enough, one for each region in
Table~\ref{tab:shapes}. In the inner case cut the cone by $|\rho|=1$. This
gives a three-dimensional polytope with faces in the planes $\rho_i=0$. It is
covered by the cones from vertex $7$ over the faces that miss it. These faces
all contain vertex $0$, so each of them is covered by the cones from $0$ over
its edges that miss $0$. This yields the tetrahedra $0127$, $0167$, $0257$, $0347$, $0367$ and $0457$. The
first two lie in region A, $0367$ in region B and the others in region C. In
the edge case the two substitutions
\[
 \frac{tw}{s^2+z^2}=\frac{y'}{7y'+6y},\qquad
 \frac{tw}{s^2+z^2}=\frac{y+y'}{7y+y'}\qquad(y,y'\ge0)
\]
eliminate $w$ and cover the two ranges.

\lead{Signs of coefficients}
What remains is that certain integer polynomials are nonnegative when all
variables are. This is clear if no coefficient is negative. Otherwise split
the region by $x_i\ge x_j$ and $x_j\ge x_i$ for two variables, and substitute
$x_i\to x_i+x_j$ in the first part and $x_j\to x_j+x_i$ in the second. The
file \data{shapes\_data.py} lists the five pairs of forms and, for each
polynomial, a finite tree of such splittings. The program \data{shapes.py}
builds the polynomials from the definitions above and checks that no
coefficient is negative at any of the $478+625$ ends. It uses only integer
arithmetic. How the forms were found plays no role.

\lead{The omitted directions}
At a configuration with $\rho>0$ the directions can be moved slightly while
two of the $\rho_i$ with independent $\lambda_i$ are adjusted to keep
$\sum_i(-1)^{i-1}p_i\rho_i\lambda_i=0$. In this way one avoids parallel and
opposite directions, and if the largest sum $\delta_{i-1}+\delta_i$ equals
$\pi/2$ one can increase it. So every remaining configuration is a limit of
configurations treated above, and both sides of the bound are continuous.
\hfill$\square$

\section{A line test for all sixteen subsets}\label{sec:lines}

The witness for Lemma~\ref{lem:prop} tests polynomial nonvanishing.
Its line need not meet the strict region.

\lead{A quartic for the four values}
Take $(u,v,\nu,r)$ affine in $t$ and use \eqref{eq:S}. Define
\[
 \Delta=\disc_x S,\quad
 K=\prod_{i\ {\rm odd},\,j\ {\rm even}}(w_i+w_j),\quad
 J=\prod_{i<j,\ i,j\ {\rm even}}(w_i-w_j),\quad
 g=s_4\Res_x(A,E).
\]
The brackets, with the common adjustment in Section~\ref{sec:selection}
if needed, are affine in the target. The four polynomials $A,B,E,O$
have total degree at most three in $(t,x)$ and $x$-degrees at most
$3,3,1,1$. Thus $S$ has total degree at most six and $x$-degree at
most four. The degree bounds in $t$ for $s_4,g,\Delta,K,J$ are
$2,11,24,9,3$. For the resultant in $g$ use the three affine roots
of $A$. The discriminant has degree six in the coefficients of $S$
and weight twelve when $[x^i]S$ has weight $i$.

Require all five degrees to be attained and the five polynomials to
be squarefree, with $\gcd(\Delta,gKJ)=\gcd(K,s_4)=1$. Set
\begin{equation}\label{eq:Qline}
   Q_*(y)=\frac{\Res_x(S,y A S_x-E)}{g}
         =a y^4+b y^3+c y^2+d y+e .
\end{equation}
The input degrees are four and six. At a zero of $s_4$ both inputs
lose their leading terms. At a zero of $\Res_x(A,E)$ a common root
kills both inputs. Thus squarefreeness of $g$ gives divisibility.
The raw coefficient of $y^i$ uses six coefficients of $S$ and four
of the other polynomial, with total $x$-weight 24. Its degree is at
most $6\cdot6+8i+3(4-i)-24=24+5i$. After division this gives $13+5i$.

Generically $Q_*$ has roots $t_i$ in reduced normalization. Multiplicativity gives
\[
       a=\pm K\Delta,\qquad e=\pm s_4^4\Res_x(E,O),\qquad
       -b/a=F .
\]
For the first identity use $\Res(S,S_x)=s_4\Delta$ and evaluate
$S$ at the roots of $A$. For the second, setting $y=0$ drops the
second input degree from six to one and contributes $s_4^5$ before
division. Then evaluate $S$ at the root of $E$. The trace identity
\eqref{eq:fan6} gives the third. Since $\Delta$ is coprime to $KJ$,
$\Delta$ divides $b$.

On strict intervals avoiding $s_4\Delta=0$, the simple roots are
locally analytic. Their meromorphic terms stay bounded since $a\ne0$,
so each extends analytically across apparent $0/0$ values.

\lead{All ties}
After common labels are canceled, any difference of two subsets occurs,
up to sign, as a factor in Table~\ref{tab:ties}, or is the full sum $F$,
which is nonzero. Here the four terms have been labeled $t_1,\ldots,t_4$
in any order. The last product is symmetric because changing the
preferred label reverses two signs.

Express each product in the elementary symmetric functions. It has
degree $k'$ and weight $w'$ with weight $i$ on the $i$th function.
Substitute $(-b,c,-d,e)/a$ and multiply by $a^{k'}$.
The degree in $t$ is at most $33k'-5w'$. The minimum total exponent
of $a,b$ is $j$. Remove $\Delta^j$ and, in the first row, $s_4^4$
to get the stated residual degree bounds. For instance the fifth row
compares one term with two, leaving $j$ unused. It has twelve ordered
factors and yields $33\cdot9-5\cdot12-24\cdot4=141$. The last row
represents the three partitions into two pairs.

\begin{center}
\small\setlength{\tabcolsep}{7pt}\renewcommand{\arraystretch}{1.19}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Product & $k'$ & $w'$ & $j$ & Degree left & Max.\ multiplicity\\
\midrule
$\prod_i t_i$                         &1&4&0&5&1\\
$\prod_{i<j}(t_i+t_j)$                &3&6&1&45&1\\
$\prod_i(F-t_i)$                      &3&4&2&31&1\\
$\prod_{i<j}(t_i-t_j)^2$              &6&12&1&114&2\\
$\prod_{i\ne j}(2t_i+t_j-F)$          &9&12&4&141&1\\
$\prod_i(2t_i-F)$                     &4&4&3&40&1\\
$\prod_{j>1}(2t_1+2t_j-F)$            &3&3&2&36&1\\
\bottomrule
\end{tabular*}
\captionof{table}{\textbf{Tests for a change of value.}
The fourth product already squares each difference. Multiplicity two
therefore still allows at most a simple zero of the difference itself.}
\label{tab:ties}
\end{center}

Require every bound to be attained and the remaining polynomials
to be coprime to $a s_4$ with no root above the indicated multiplicity.
These are common-root tests with derivatives through order one or two.
All ties on the intervals in question are then isolated and simple.

\lead{A double root}
At a simple zero of $\Delta$, the leading coefficient of $S$ is
nonzero. The quartic has exactly one double root with square-root
splitting. Indeed two double roots or a triple root give Sylvester
corank at least two, forcing higher vanishing of the determinant.
After the two simple roots are removed the quadratic discriminant
has a simple zero.

Require $c,d,e,d^2-4ce$ nonzero at every such point. Coprimality with
$g$ and $e\ne0$ keep $A,E$ nonzero at the roots of $S$. The two
merging terms therefore have opposite simple poles in the square-root
parameter. The remaining two have finite limits $l_1,l_2$, the two
roots of $cy^2+dy+e$ since the other two values escape to infinity.
The sum of the merging terms extends analytically, with limit
\[
      W=-b_1/a_1+d/c,\qquad a_1=a/\Delta,\qquad b_1=b/\Delta .
\]
A bounded selection must keep both merging terms or neither close
to the fold. To separate the eight subset sums of $(W,l_1,l_2)$
require $b_1,W$ and the following expressions to be nonzero there,
\[
       W\pm(l_1+l_2),\qquad
       (W\pm l_1)(W\pm l_2),\qquad W^2-(l_1-l_2)^2 .
\]
These and the preceding tests exclude every possible equality.
Thus a continuous selection uses the same analytic extension on
both sides of the fold.

\lead{An exact witness}
The program \data{contacts.py} uses the line
\[
              h=1/2,\qquad (u,v,\nu,r)=(2t+1,3t-2,7t+13,5t-1).
\]
It builds $E,O$ directly from brackets, for example
$E=c_3 b_{23} b_{46}+c_4 b_{24}b_{46}+c_5 b_{24}b_{56}$.
It checks the divisions and degrees, constructs all seven symmetric
polynomials, and checks each multiplicity and all 24 discriminant
zeros by polynomial gcds over the rationals after clearing denominators.

The degree bounds and forced divisions hold throughout the family
where the preliminary tests hold. Attainment of all degrees prevents
a multiple root from disappearing at infinity under specialization.
The remaining nonvanishing tests are Zariski open in the coefficients
of the line and flag, by the resultant or the common-root tests just
given. The witness makes them nonempty. For fixed flags passing that
witness, generic real lines are therefore dense. Regularity of the
marked chart on a dense open set follows from Section~\ref{sec:triple}
and persists nearby. Lines contained in its algebraic exclusions can
also be discarded. This proves the three assertions used in
Lemma~\ref{lem:prop}.

\section{Reproducing the example and the algebra}\label{sec:checks}

For Table~\ref{tab:opening} use the coordinates \eqref{eq:Z},
$h=1/2$, $\nu=-4/19$ and $(u,v,r)=10^{-24}a+s^2\,10^{-15}b$, where
\[
 a=\begin{pmatrix}
 116866261514997234222473\\222118311637318361688318\\235571356152783820901608
 \end{pmatrix},\qquad
 b=\begin{pmatrix}
 132437340876\\10793345893186\\-1687418997205
 \end{pmatrix}.
\]
Only $1/1000\le s\le1/4$ is used. These rational numbers approximate
a path toward a finite triple. No claim about $s=0$ is needed.
The ordered root is in $(-1,0)$ in the $x$ coordinate. For the other
three put $1/x=(1+s y)/100$. The intervals in $y$ are
$(-1.1,-0.9)$, $(-0.2,0.2)$ and $(0.9,1.1)$ in table order.
Endpoint signs throughout the segment follow by exact real-root
counts. The four disjoint brackets exhaust the quartic. The fifteen
spinor brackets are nonzero, and resultants exclude zeros of any of
the twenty three-row determinants on these roots.

\lead{Checks used in the arguments}
Run \data{python3 -B build.py -{}-checks-only} from the accompanying
source directory. The inequalities behind Proposition~\ref{prop:shapes} use
\data{shapes.py} with the data in \data{shapes\_data.py}. The check of the conics at \eqref{eq:base} and the
coefficient calculation \eqref{eq:det} use \data{triple.py}. The
algebraic certificate for Lemma~\ref{lem:prop} is \data{contacts.py},
including the polynomial tests in Table~\ref{tab:ties} and the
limiting fold \eqref{eq:scaled}. These computations use integers or
rationals. Openness, continuation through chambers and stability
under perturbation are arguments in the text.

\lead{Supplementary checks}
The program \data{exact.py} starts from 300 rational configurations. It
compares the share from \eqref{eq:circle} and the fan with \eqref{eq:inverse}
and with \eqref{eq:rho}, and it tests Lemmas~\ref{lem:knots}
and~\ref{lem:star}, the hexagon family and the insertion of a seventh row.
The program \data{shares.py} checks the rational segment, isolates the
four roots at each listed target and evaluates the percentages with
real balls. The program \data{trace.py} compares 72 marked determinants,
expands the trace on 1,008 sign lines and checks 2,176 boundary residues
against their four-row expressions, including the sum against the fan.
The program \data{geometry.py} checks the circle identities, directional
deletions and the six-point family. For a separate comparison on eight
quartics see \data{pencil.py} and Appendix~\ref{sec:direct}.
These finite comparisons illustrate the formulas. The uniform bound
uses the area argument in Section~\ref{sec:bound}, and the exact bound uses
the arguments in Section~\ref{sec:exact} together with \data{shapes.py}.

\begingroup\small
\pdfbookmark[1]{References}{paper.references}

\endgroup

\section*{A note on process}
{\small\noindent
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research program.

The decision to circulate this paper, and the judgment that the process behind it makes the results worth a referee's time, are the author's. The results are offered as proof candidates pending external review. No priority claim is made.\par}

\vfill
\noindent\begin{minipage}{\linewidth}
\footnotesize\color{dim}\textcopyright\ 2026 Adam Guetz. Text and figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The accompanying original code is licensed under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.\end{minipage}

\end{document}